%% file: main.tex
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\hypersetup{pdftitle={No linear centering gap for octagons near an affine-regular hexagon},pdfauthor={Robert Barritz}}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}

\newcommand{\conv}{\operatorname{conv}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Cstar}{C_*}

\PaperTitle{No linear centering gap for octagons near an affine-regular hexagon}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{2 November 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
The vertex index \(V(K)\) minimizes the sum of the gauges of the actual
vertices of a polygon enclosing an origin-symmetric planar convex body.
Let \(W(K)\) restrict this minimum to quadrilaterals centered at the origin.
For every linear deformation of four antipodal vertex pairs giving octagons
that converge to the affine-regular hexagon \(H\), we obtain a common finite
right first derivative for \(V\) and \(W\). Consequently
\(W(K_\eps)-V(K_\eps)=o(\eps)\).
For fixed generic directions the two individual expansions have
\(O(\eps^2)\) remainders, and their common coefficient is explicit.
The proof treats both vertex splitting and insertion into opposite edge
interiors. It localizes arbitrary actual minimizers, retains both coalescing
containment constraints, and reduces the first-order costs to convex
symmetric functions of the radial parameters. A separate full-objective
clipping argument handles a shrinking gauge plateau. Hausdorff
Lipschitz control closes degenerate directions without asserting a uniform
quadratic rate. The result is conditional on the earlier candidate minimum,
pentagon bound and complete quadrilateral equality classification for \(H\).
\end{abstract}
\PaperAssuranceStatus{The results are provisional candidate theorems,
conditional on the stated earlier candidate results for the hexagon.
The research proof and preceding manuscript received adversarial AI
correctness review, and exact finite checks support the algebra and
enclosure predicates. The continuous arguments
and imported premises have not received the human or mechanical verification
needed to treat the conclusions as established. No qualified human
mathematical examination or formal proof verification is documented.}

\input{math.tex}

\section{Scope, further extensions, and assurance}\label{sec:assurance}
\paragraph{Scope and further directions.}
The conclusion concerns four labelled antipodal pairs moving linearly, with
limit \(H\) and eight actual vertices for every sufficiently small positive
parameter. The generic error constants depend on the fixed direction.
The boundary conclusion is \(o(\eps)\), without a uniform quadratic estimate.
Equality of the first derivatives does not assert equality of the values or
centeredness of all minimizing polygons. No effective cutoff, second-order
classification for arbitrary directions, higher-vertex extension or global
planar extremum is obtained. Quantitative boundary rates and the behavior of
more general polygonal deformations are separate questions. The deposited
candidate results giving quadratic and cubic gaps in selected families remain compatible with the
present first-order result.

\paragraph{Research standard, status and verification.}
The author uses the AI Assisted Mathematical Research Public Release Standard
(AIM-R), the author's own published research and verification protocol,
version~2.6, editorial edition~2~\cite{AIMR}, with its organization and
readability companion~\cite{Readability}. The conclusions and the imported
hexagon results retain candidate status. The written proof supplies the
continuous localization, coverage, collar and boundary arguments.
Exact finite checks support named identities and feasibility predicates;
they do not mechanically certify those continuous statements.
The accompanying Public Research Assurance Record maps the claims,
dependencies, completed checks and remaining assurance. The protocol is not
external accreditation or certification.

\paragraph{AI assistance and actual human assessment.}
OpenAI Codex assisted substantively with proof development, programming and
exposition. ChatGPT (OpenAI) provided adversarial AI review of the research
proof component; Claude (Anthropic) provided adversarial AI correctness
review of the preceding manuscript, both conditional on the hexagon premises.
The report records the examined editions, actual review conditions and
checked clarification successor. Claude's accompanying exposition assessment
is informative but does not meet the required fresh-context conditions.
Robert Barritz directed the work, commissioned checks and review, and retains
release and correction responsibility. No qualified human mathematical
examination is documented. AI assessment is not evidence of human
mathematical understanding.

\paragraph{Tool and Computational Resource Disclosure.}
Python with SymPy checks exact identities and first-order containment
predicates. A separate reviewer-written implementation reconstructs
line intersections and representative feasibility constraints.
Floating-point tangent linear programs and direct vertex optimizations are
diagnostics, not proof premises. The exact replay requires neither a numerical
solver, accelerator, network nor an external AI service. The report records
versions, arithmetic, actual run scope and measured local resource use.

\paragraph{Reproducibility and supporting material.}
The accompanying archive and report are identified by
\begin{quote}\footnotesize
\nolinkurl{PLANAR_NO_LINEAR_GAP_SUPPORT_V1_20261102.zip}\\
\nolinkurl{report/PLANAR_NO_LINEAR_GAP_VERIFICATION_REPORT_V1_20261102.pdf}.
\end{quote}
The support's \texttt{README.md} and \texttt{verify\_support.py} distinguish
integrity from finite exact replay. It contains the article sources,
frozen dependency articles, received review, checkers and assurance record.
Hashes bind editions; they do not establish mathematical correctness.

\paragraph{Reuse and declarations.}
Original text, code and data are offered under CC0~1.0 Universal.
Cited works and software retain their applicable rights.

\paragraph{Corrections.}
Reports may be submitted at \url{https://tally.so/r/XxVr7O}, identifying
the edition and affected statement. Robert Barritz retains correction
responsibility. Released editions will be preserved, with substantive
corrections linked to the versions they affect under the response process
recorded in the support.

\end{document}

%% file: math.tex
\section{Introduction}\label{sec:introduction}

For an origin-symmetric planar convex body \(K\) with nonempty interior,
write \(N_K(x)=\inf\{t>0:x\in tK\}\). The cost of an enclosing polygon is
\[
 c_K(P)=\sum_{x\in\operatorname{vert}P}N_K(x),\qquad P\supset K,
\]
where the sum counts distinct actual extreme vertices. The vertex index
\(V(K)=\inf_{P\supset K}c_K(P)\) allows all finite enclosing polygons.
Its centered quadrilateral restriction is
\[
 W(K)=\inf_{\substack{P\supset K\\P=-P,\;\#\operatorname{vert}P=4}}c_K(P).
\]
Thus \(V\le W\). We study their first derivatives when a symmetric
octagon emerges from the affine-regular hexagon.

Put
\begin{equation}\label{eq:constants}
 H=\conv\{\pm e_1,\pm e_2,\pm(1,1)\},\quad
 \rho=\sqrt2,\quad T=1+\rho,\quad B=T/2,\quad\Cstar=3+2\rho .
\end{equation}
Selected octagon families have \(V<W\), including quadratic and cubic
gaps \cite{QuadraticGap,LSlice}. Here we show that the first derivatives
agree for every linear four-pair octagon path at \(H\). The following
previously stated candidate results are used as explicit conditional
premises:
\begin{enumerate}
\item[(H1)] \(V(H)=W(H)=\Cstar\), and every genuine five-vertex enclosure
of \(H\) costs at least \(6\)
\cite[Theorem~1.1 and Section~5]{Hexagon}.
\item[(H2)] Every minimum quadrilateral enclosure of \(H\), after cyclic
labelling, belongs to one of the three families \(R^j\bar P(Q,S)\),
\(j=0,1,2\), where
\begin{equation}\label{eq:equality-family}
 \begin{gathered}
 R(x,y)=(x-y,x),\qquad z=Q+S=T,\quad Q,S\ge1,\\
 \bar P(Q,S)=
 \left(\left(\frac z{z-1},\frac S{z-1}\right),(0,Q),
 \left(-\frac z{z-1},-\frac Q{z-1}\right),(0,-S)\right).
 \end{gathered}
\end{equation}
This is the complete equality-set statement of
\cite[Lemma~3.1]{FirstOrder}. The source phrases it as ``up to a linear
symmetry of \(H\) and cyclic vertex labels'' and explicitly states that
these three orientations suffice.
\end{enumerate}
We do not re-prove their full earlier proofs; the conclusions below retain
this conditional status. The value in (H1) corrects the value \(6\)
asserted for affine-regular hexagons in the abstract and Remark~2 after
Theorem~4.1 of \cite{BL}. The explicit enclosure of cost \(204/35<6\)
in \cite[Section~1]{Hexagon} already contradicts that earlier equality.

\begin{theorem}[No linear centering gap]\label{thm:main}
Assume\/ \textup{(H1)--(H2)}. Suppose
\begin{equation}\label{eq:linear-path}
 K_\eps=\conv\{\pm(a_i+\eps b_i):i=1,\ldots,4\},\qquad K_0=H,
\end{equation}
has eight actual vertices for every sufficiently small \(\eps>0\).
There is a finite real \(\kappa\), depending on the path, such that
\[
 V(K_\eps)=\Cstar+\kappa\eps+o(\eps),\qquad
 W(K_\eps)=\Cstar+\kappa\eps+o(\eps).
\]
Consequently \(W(K_\eps)-V(K_\eps)=o(\eps)\).
For each fixed generic direction in the normal forms of
Propositions~\ref{prop:splitting} and \ref{prop:edge}, both separate
remainders and their gap are \(O(\eps^2)\).
\end{theorem}

Here and below, a \emph{generic direction} means fixed normal-form
coefficients in the open cones \(0<\gamma<\delta\) for vertex splitting
\eqref{eq:split-family}, or \(0<\sigma<1\),
\(\eta=a-\sigma\alpha>0\) for edge insertion \eqref{eq:edge-family}.
The internal switching thresholds \(\delta=B\gamma\),
\(\delta=B(\delta-\gamma)\) and \(2\gamma=\delta\) are included;
their ties are handled in Section~\ref{subsec:split-upper}.

The assertion concerns actual minima, not a comparison of two chosen
constructions. It does not imply exact equality \(V=W\), centeredness of
optimizers, an effective parameter cutoff, or a uniform quadratic rate
at degenerate directions. Indeed \eqref{eq:equality-family} contains
noncentered minimizers. The comparison must center their first-order
\emph{cost}, rather than their entire minimizing polygons.

The proof first localizes every actual minimizer to the complete compact
equality set of \(H\). Necessary side inequalities eliminate two opposite
corners through positive dual bounds. Ordinary gauge cusps reset the two
remaining transverse coordinates in these lower functions. In the one
orientation with a short plateau, the crux is to clip the \emph{full}
corner-plus-gauge objective. Retaining both coalescing body points makes
the resulting first coefficient convex and symmetric in the radial
variables, so it has a centered minimum. Quadratic radial growth absorbs
arbitrary radial drift; feasible centered enclosures then match the
lower bound. Separate vertex-splitting and edge-interior calculations
cover all limiting configurations, and a uniform metric estimate closes
the boundary directions.

\section{Metric control and actual minimizers}\label{sec:localization}

\begin{lemma}[Metric comparison]\label{lem:metric}
For \(I=V,W\), invertible linear maps preserve \(I\), and
\begin{equation}\label{eq:metric}
 \frac{1-d}{1+d}I(K)\le I(L)\le\frac{1+d}{1-d}I(K)
 \quad\text{if}\quad (1-d)K\subset L\subset(1+d)K,\quad0<d<1.
\end{equation}
Both indices are uniformly locally Lipschitz in Hausdorff distance near \(H\).
\end{lemma}
\begin{proof}
The identity \(N_{AK}(Ax)=N_K(x)\) proves linear invariance.
Scaling an enclosure of \(K\) by \(1+d\) encloses \(L\), and
\(N_L((1+d)x)\le(1+d)N_K(x)/(1-d)\). This proves the upper bound;
applying the same argument to
\(L/(1+d)\subset K\subset L/(1-d)\) proves the lower one. Actual vertices scale
bijectively and centered quadrilaterals remain centered. The Banach--Mazur
comparison for \(V\) appears in \cite[Lemma~3.5]{BL}; this direct
proof applies to both indices.

All bodies in a small neighborhood of \(H\) have inradius at least \(r>0\)
and a uniform index upper bound \(M\), supplied by a fixed enlarged
centered quadrilateral. Hausdorff distance \(h<r/2\) gives
\((1-h/r)K\subset L\subset(1+h/r)K\) by support functions.
Then \eqref{eq:metric} bounds the change of either index by \(4Mh/r\).
The Lipschitz constant is therefore independent of the nearby direction.
\end{proof}

\begin{lemma}[Localization]\label{lem:localization}
Under\/ \textup{(H1)--(H2)}, for \(K_\eps\to H\) the two minima are attained
when \(\eps\) is small. Every actual unrestricted minimizer is then a
quadrilateral, and all such cyclic lists approach the compact union
\eqref{eq:equality-family}. Centered limits have \(Q=S=B\).
\end{lemma}
\begin{proof}
A triangle containing an origin-symmetric body costs at least \(6\).
Write \(0=\sum_{i=1}^3\lambda_i p_i\), with \(\lambda_i>0\) and
\(\sum_i\lambda_i=1\). The \(i\)-th barycentric coordinate of
\(-p_i/N_K(p_i)\in K\) is
\(\lambda_i(1+1/N_K(p_i))-1/N_K(p_i)\).
Nonnegativity gives \(N_K(p_i)\ge1/\lambda_i-1\); summing and
\(\sum_i1/\lambda_i\ge9\) prove the bound.
Every actual enclosing vertex has gauge at least \(1\), since an
interior point of \(K\) is interior to the enclosure. Thus six or more
vertices also cost at least \(6\).

A slightly enlarged centered minimum for \(H\) has cost
\(\Cstar+o(1)<6\) for \(K_\eps\). Minimizing sequences use at most five
vertices and have bounded coordinates. A convergent subsequence of the
lists still encloses the body. Deleting redundant or merged limit slots
does not increase cost, proving attainment; centered lists remain
centered.

Now let \(\eps_n\downarrow0\) and take actual minimizers. Pass to a
fixed list length and a convergent subsequence. By
Lemma~\ref{lem:metric}, its limiting slot sum equals \(\Cstar\) and
its hull contains \(H\). A redundant or merged limiting slot still
has gauge at least \(1\); removing it would give an \(H\) enclosure
costing at most \(\Cstar-1\), contradicting (H1). A genuine limiting
triangle or pentagon costs at least \(6\), also impossible. The limit
is therefore a minimum quadrilateral of \(H\), and (H2) applies.
A sequence outside a fixed neighborhood of the compact equality union
would contradict this subsequence argument. A member of that union
is centered precisely when \(Q=S=B\).
\end{proof}

No differentiable optimizing path or supporting-side property has been
assumed. The subsequent lower bounds apply to every actual nearby
minimizer.

\section{Corner bounds, cusp coordinates and radial growth}\label{sec:lower}

Write \(z=Q+S\), \(L=z-1\), with raw \(Q,S\) in a fixed neighborhood of
the compact equality segment. They remain positive, but may be below \(1\).
The unperturbed radial cost satisfies
\begin{equation}\label{eq:radial-G}
 G(z)=z+\frac{2z}{z-1},\qquad
 G(z)-\Cstar=\frac{(z-T)^2}{z-1}.
\end{equation}

A contact list \((h_A,h_B,h_C,h_D)\) assigns these points to the sides
\(pq,qr,rs,sp\), respectively. Retain \(q,s\) as coordinates and form
the relaxed intersections \(p^*=(qh_A)\cap(sh_D)\) and
\(r^*=(qh_B)\cap(sh_C)\), where \((ab)\) denotes the line through \(a,b\).
The relaxed polygon need not enclose the body.

At zero, pulled back by \(R^j\), necessary containment gives
\begin{equation}\label{eq:corner-inequalities}
 \begin{aligned}
 (Q-1)p_x+p_y&\ge Q,& S p_x-p_y&\ge S,\\
 -Q r_x+r_y&\ge Q,& (1-S)r_x-r_y&\ge S.
 \end{aligned}
\end{equation}
For example, the first is the directed side determinant for \(pq\)
and the contained point \((1,1)\), with \(q=(0,Q)\).
Adding each pair with weights \(1/L\) bounds \(p_x\) and \(-r_x\)
from below. Both weights are positive, including at \(Q=1\) or \(S=1\).
The contact matrices are invertible there. On a common small neighborhood,
their perturbed dual representations of the selected gauge forms
retain positive coefficients. Hence every permitted contact/gauge
choice yields a necessary lower bound for an arbitrary actual polygon;
a finite maximum of these bounds remains valid. Neither supporting
sides nor feasibility of the relaxed intersection is required.

\subsection{Explicit ordinary-cusp reduction}\label{subsec:cusp}

For the two locally active polar forms \(\ell_1,\ell_2\) at \(q\), use
\begin{equation}\label{eq:active-coordinates}
 \begin{aligned}
 Q&=\tfrac12(\ell_1+\ell_2)\cdot q,&
 \xi&=(\ell_1-\ell_2)\cdot q,\\
 S&=-\tfrac12(\ell_1+\ell_2)\cdot s,&
 \zeta&=(\ell_1-\ell_2)\cdot s.
 \end{aligned}
\end{equation}
The coordinate maps are invertible. Opposite forms are active at \(s\),
so
\begin{equation}\label{eq:cusp-gauges}
 N_{K_\eps}(q)=Q+\tfrac12|\xi|,\qquad
 N_{K_\eps}(s)=S+\tfrac12|\zeta|.
\end{equation}
Table~\ref{tab:active} gives every ordinary row. The forms are defined in
\eqref{eq:split-normals} and \eqref{eq:edge-normals}; the missing splitting
orientation \(1\) is the separate plateau case.
\begin{table}[htbp]
\centering
\begin{tabular}{lll}
\hline
Stratum&Orientation&Ordered active pair\\ \hline
Vertex splitting&\(0\)&\((n_1,n_2)\)\\
Vertex splitting&\(2\)&\((-n_0,-n_1)\)\\
Edge insertion&\(0\)&\((n_1,n_2)\)\\
Edge insertion&\(1\)&\((n_2,-n_l)\)\\
Edge insertion&\(2\)&\((-n_u,-n_1)\)\\ \hline
\end{tabular}
\caption{Ordinary active pairs. The edge rows require the factored
normal comparison \eqref{eq:edge-normal-gap}.}\label{tab:active}
\end{table}

\begin{lemma}[Ordinary transverse reset]\label{lem:corner-reset}
Fix a generic direction from either normal form below. In each ordinary
row of Table~\ref{tab:active}, every sufficiently nearby actual quadrilateral
has cost at least its zero-transverse relaxed lower cost plus a
nonnegative multiple of \(|\xi|+|\zeta|\). The estimate holds on one
fixed neighborhood simultaneously for all required contact/gauge branches.
\end{lemma}
\begin{proof}
At zero, pull back by \(R^j\). Then
\(q=(\xi,Q+\xi/2)\), \(s=(\zeta,-S+\zeta/2)\). The contact systems are
\begin{equation}\label{eq:transverse-systems}
 \begin{aligned}
 (Q-1+\xi/2)p_x^*+(1-\xi)p_y^*&=Q-\xi/2,\\
 (S-\zeta/2)p_x^*+(\zeta-1)p_y^*&=S-\zeta/2,\\
 (-Q-\xi/2)r_x^*+(1+\xi)r_y^*&=Q+\xi/2,\\
 (1-S+\zeta/2)r_x^*+(-1-\zeta)r_y^*&=S+\zeta/2 .
 \end{aligned}
\end{equation}
At \(\xi=\zeta=0\), their solutions are
\(p^*=(z/L,S/L)\), \(r^*=(-z/L,-Q/L)\).
Differentiation with \(Q,S\) fixed gives
\begin{equation}\label{eq:transverse-cancellation}
 \mathrm d p_x^*=\mathrm d r_x^*
 =-\frac{(Q-\tfrac12)\,\mathrm d\xi+
             (S-\tfrac12)\,\mathrm d\zeta}{L^2}.
\end{equation}
The selected star sum \(p_x^*-r_x^*\) therefore has zero transverse
derivative for all nearby positive raw \(Q,S\), not only for \(z=T\).
Coalescing contact choices have identical contacts at zero, and split
star-gauge choices have identical limiting forms. Every member of the
finite branch list has this cancellation.

Let \(F_b(\eps,Q,S,\xi,\zeta)\) denote a branch's selected star sum.
First choose a compact outer product neighborhood and a small parameter
interval on which all denominators stay nonzero, all dual coefficients
stay positive, and
\[
 |\partial_\xi F_b|<\tfrac14,\qquad|\partial_\zeta F_b|<\tfrac14
\]
for every branch. Continuity, finiteness and compactness permit the common
choice. Only then choose an inner neighborhood whose reset segments stay
inside the outer one. For \(F=\max_bF_b\),
\[
 F(\eps,Q,S,\xi,\zeta)\ge F(\eps,Q,S,0,0)
                              -\tfrac14(|\xi|+|\zeta|).
\]
Combining the necessary star bound with \eqref{eq:cusp-gauges} yields
\[
 c_{K_\eps}(P)\ge Q+S+F(\eps,Q,S,0,0)
                              +\tfrac14(|\xi|+|\zeta|).
\]
No continuity of a maximizing branch or displacement bound on minimizers
is needed. Reset configurations only evaluate lower functions and may be
infeasible polygons.
\end{proof}

The splitting ordinary pairs have strict limiting gaps from competitors.
The edge pairs, whose competing forms coincide at zero, are justified
by \eqref{eq:edge-normal-gap}. No radial clamp to \(Q,S\ge1\) is used:
all subsequent convex-center comparisons hold for every positive raw
pair in the chosen neighborhood.

\subsection{Uniform error and arbitrary radial drift}\label{subsec:radial}

The calculations below give, in orientation \(j\),
\begin{equation}\label{eq:general-lower}
 c_{K_\eps}(P)\ge G(z)+\eps h_j(z)-C\eps^2,
\end{equation}
with \(h_j\) Lipschitz near \(T\). For a fixed generic direction, the
remainders are uniform on a fixed compact collar. There are finitely
many rational branches with nonvanishing denominators; after plateau
clipping the cap variables divided by \(\eps\) range over a fixed
bounded set. Finite maxima and positive parts preserve a common
\(O(\eps^2)\) error.

Let \(d=z-T\), let \(c>0\) bound \(1/L\) below, and let \(M\) be a
Lipschitz constant of \(h_j\). Equation~\eqref{eq:radial-G} gives
\begin{equation}\label{eq:complete-square}
 \begin{aligned}
 G(z)+\eps h_j(z)-C\eps^2
 &\ge\Cstar+\eps h_j(T)+cd^2-\eps M|d|-C\eps^2\\
 &\ge\Cstar+\eps h_j(T)
               -\left(C+\frac{M^2}{4c}\right)\eps^2.
 \end{aligned}
\end{equation}
This treats arbitrary radial displacements, including order
\(\sqrt\eps\), without assuming \(z-T=O(\eps)\) or exchanging a pointwise
expansion and minimization. Matching feasible centered enclosures at
\(z=T\) will give the common coefficient \(\min_jh_j(T)\).

\section{Vertex splitting}\label{sec:splitting}

The first generic normal form is
\begin{equation}\label{eq:split-family}
 \begin{gathered}
 K_\eps=\conv\{\pm e_1,\pm e_2,\pm v_\eps,\pm w_\eps\},\\
 v_\eps=(1+\alpha\eps,1+\beta\eps),\qquad
 w_\eps=(-1+\gamma\eps,\delta\eps),\qquad 0<\gamma<\delta.
 \end{gathered}
\end{equation}
All coefficients are fixed. The counterclockwise order is
\(e_1,v_\eps,e_2,w_\eps,-e_1,-v_\eps,-e_2,-w_\eps\).
Its four distinct consecutive turns are
\[
 \begin{gathered}
 1+(\alpha+\beta)\eps,\qquad
 1+(\alpha-\beta-\delta)\eps
                     +(\beta\gamma-\alpha\delta)\eps^2,\\
 (\delta-\gamma)\eps,\qquad
 \gamma\eps+(\beta\gamma-\alpha\delta)\eps^2 .
 \end{gathered}
\]
They are positive for sufficiently small \(\eps>0\).
Writing \(\theta=\gamma/\delta\in(0,1)\), the exact polar forms are
\begin{equation}\label{eq:split-normals}
 \begin{aligned}
 n_0&=\left(1,-\frac{\alpha\eps}{1+\beta\eps}\right),&
 n_1&=\left(-\frac{\beta\eps}{1+\alpha\eps},1\right),\\
 n_2&=\left(-\frac{1-\delta\eps}{1-\gamma\eps},1\right),&
 n_3&=(-1,\theta).
 \end{aligned}
\end{equation}
The gauge is \(\max_{0\le i\le3}|n_i\cdot x|\). Each form equals \(1\)
on its designated two consecutive body vertices. At zero, \(n_3\) lies
strictly inside a polar edge. The ordinary cusps of orientations \(0,2\)
therefore have the strict active-pair gaps used in Table~\ref{tab:active}.
Their selected star forms are \(n_0,-n_0\) and \(n_2,-n_2\), respectively.

\begin{proposition}[Generic splitting coefficient]\label{prop:splitting}
Under\/ \textup{(H1)--(H2)}, the family \eqref{eq:split-family} satisfies
\[
 V(K_\eps)=\Cstar+\kappa\eps+O(\eps^2),\qquad
 W(K_\eps)=\Cstar+\kappa\eps+O(\eps^2),
\]
where \(\kappa=\min\{\kappa_0,\kappa_1,\kappa_2\}\) and
\begin{equation}\label{eq:splitting-coefficients}
 \begin{aligned}
 \kappa_0&=B[-\alpha+2\beta+2(\delta-B\gamma)_+],\\
 \kappa_1&=B[2\alpha-\beta+\min(0,2\gamma-\delta)],\\
 \kappa_2&=B[-\alpha-\beta+
                   \max\{\rho(\gamma-\delta),-\gamma-\delta\}].
 \end{aligned}
\end{equation}
Here \(x_+=\max(x,0)\). The constants and cutoff may depend on the
fixed generic coefficients.
\end{proposition}

\subsection{Both coalescing constraints are necessary}\label{subsec:coalescing}

After the ordinary reset, orientation \(0\) has \(q=Qe_2\), \(s=-Se_2\).
Start with contact list
\((v_\eps,w_\eps,-v_\eps,-w_\eps)\). At the two opposite star corners
one may independently replace \(w_\eps\) by \(-e_1\) and \(-w_\eps\)
by \(e_1\). All four choices give necessary lower bounds.

The sign convention for these comparisons is important. For a
counterclockwise polygon, define
\begin{equation}\label{eq:residual}
 D_i(g)=\det(P_{i+1}-P_i,g-P_i).
\end{equation}
Containment requires \(D_i(g)\ge0\); a positive residual is slack.
If an old contact polygon has an omitted-point residual
\(\eps r_i+O(\eps^2)\), failure occurs when \(r_i<0\).
To see the factor \(1/L\), let \(a_A\cdot x=c_A\) be the unchanged
contact line and \(a'_D\cdot x=c'_D\) the alternative one, with signs
chosen so that \(a'_D\cdot p^*-c'_D=D_i(g)\) at the old intersection.
If \(p'\) is the new intersection, then
\[
 a_A\cdot(p'-p^*)=0,\qquad
 a'_D\cdot(p'-p^*)=-D_i(g).
\]
Write the selected gauge form as
\(n=\lambda'_A a_A+\lambda'_D a'_D\).
The positive dual weight from \eqref{eq:corner-inequalities} gives
\(\lambda'_D=1/L+O(\eps)\), in every orientation since \(\det R=1\).
Consequently
\[
 n\cdot(p'-p^*)=-\lambda'_D D_i(g)
               =-\frac{\eps r_i}{L}+O(\eps^2).
\]
The maximum of its two necessary lower bounds therefore contributes
\begin{equation}\label{eq:negative-residual}
 \frac{\eps(-r_i)_+}{L}+O(\eps^2).
\end{equation}
The choices and corrections at opposite corners are independent.

The line-intersection calculations can be checked by the elementary rule
\[
 A_0x_0=c_0,\qquad A_0x_1=c_1-A_1x_0
 \quad\text{for}\quad A(\eps)x(\eps)=c(\eps).
\]
For the moving-contact relaxation it gives the first coefficient
\[
 f_{0,w}=\frac z{L^2}[-\alpha+2\beta+2\delta-\gamma z].
\]
The omitted fixed-point residual coefficients are
\(z(\delta-\gamma Q)/L\) and \(z(\delta-\gamma S)/L\).
Hence the corrected first coefficient is
\begin{equation}\label{eq:f0}
 \begin{aligned}
 f_0(Q,S)
 &=f_{0,w}+\frac z{L^2}
              [(\gamma Q-\delta)_++(\gamma S-\delta)_+]\\
 &=\frac z{L^2}
     [-\alpha+2\beta+(\delta-\gamma Q)_++(\delta-\gamma S)_+].
 \end{aligned}
\end{equation}
The first line makes explicit that negative residual, not positive
slack, incurs the correction.

For orientation \(2\), the reset is \(q=-Qv_\eps\), \(s=Sv_\eps\).
The old fixed contact list is \((-e_1,-e_2,e_1,e_2)\), with
\(w_\eps,-w_\eps\) retained as alternatives to \(-e_1,e_1\).
The fixed-contact coefficient and omitted moving-point residuals are
\[
 f_{2,\mathrm{fixed}}
   =\frac z{L^2}[-\alpha-\beta+(\gamma-\delta)L],\qquad
 r_Q=\frac zL[\delta-Q(\delta-\gamma)],\quad
 r_S=\frac zL[\delta-S(\delta-\gamma)].
\]
The same negative-residual rule gives
\begin{equation}\label{eq:f2}
 f_2(Q,S)=\frac z{L^2}
 \left[-\alpha-\beta+(\gamma-\delta)L
       +(Q(\delta-\gamma)-\delta)_+
       +(S(\delta-\gamma)-\delta)_+\right].
\end{equation}
Keeping only the two choices in which both contacts are fixed or both
are moving would omit mixed branches when \(Q\ne S\).

At fixed \(z\), both positive-part sums are convex in \(Q\), with
\(S=z-Q\), and invariant under \(Q\leftrightarrow S\).
Their centered value is no larger than their value at any other
positive raw pair. The resulting first-coefficient lower bounds are
\begin{equation}\label{eq:h0h2}
 \begin{aligned}
 h_0(z)&=\frac z{L^2}[-\alpha+2\beta+(2\delta-\gamma z)_+],\\
 h_2(z)&=\frac z{L^2}
       [-\alpha-\beta+\max\{(\gamma-\delta)L,-\gamma-\delta\}].
 \end{aligned}
\end{equation}
Together with Lemma~\ref{lem:corner-reset}, these bounds apply to every
localized actual quadrilateral. The old single-contact construction
alone would not justify them.

\subsection{The plateau requires the full cost}\label{subsec:plateau}

For orientation \(1\), use the radial form \(n_3\) to write
\[
 q=(-Q+\theta y,y),\qquad s=(S-\theta Y,-Y).
\]
The three locally relevant forms give exactly
\begin{equation}\label{eq:plateau-excess}
 \begin{gathered}
 N_{K_\eps}(q)-Q
   =\max\{0,-A_\eps y,B_\eps(y-\delta Q\eps)\},\\
 A_\eps=\theta-\frac{\alpha\eps}{1+\beta\eps},\qquad
 B_\eps=\frac{1-\theta}{1-\gamma\eps}.
 \end{gathered}
\end{equation}
Indeed \(n_3\cdot q=Q\); the opposite \(n_0\) form gives the second
entry, and \(n_2\) gives the third. Other forms have a strict local
gap. For fixed generic coefficients \(A_\eps,B_\eps>0\) when \(\eps\)
is small, so the zero-excess interval is \([0,\delta Q\eps]\).
Its endpoints are \(-Qe_1,Qw_\eps\). The same holds for \(s,Y,S\).

The contacts are \((e_2,-v_\eps,-e_2,v_\eps)\), and the selected star
forms are \(n_1,-n_1\). Denote their smooth selected star sum by \(F\).
Its slope can be read from
the ordinary-cusp coordinates at zero. The ordered pair
\((n_2,-n_0)=((-1,1),(-1,0))\) gives
\[
 Q_{\mathrm c}=Q+(\tfrac12-\theta)y,\qquad \xi=y,
 \qquad
 S_{\mathrm c}=S+(\tfrac12-\theta)Y,\qquad \zeta=-Y.
\]
The zero-transverse star sum is \(2z_{\mathrm c}/(z_{\mathrm c}-1)\),
where \(z_{\mathrm c}=Q_{\mathrm c}+S_{\mathrm c}\), and its transverse
derivatives vanish by \eqref{eq:transverse-cancellation}.
Thus the chain rule gives, at \(y=Y=0\),
\[
 \partial_y F=\partial_Y F
   =-\frac{2}{L^2}(\tfrac12-\theta)
   =\frac{2\theta-1}{L^2}.
\]
At \(z=T\) it equals \(\theta-\tfrac12\), which need not vanish.
Adding the exterior gauge derivatives from
\eqref{eq:plateau-excess} gives
\[
 (\theta-\tfrac12)-\theta=-\tfrac12
 \quad\text{to the left},\qquad
 (\theta-\tfrac12)+(1-\theta)=\tfrac12
 \quad\text{to the right}.
\]
Choose an outer collar on which these full-cost slopes stay bounded
away from zero, then an inner collar whose clipping segments remain
inside it. Integrating one-sided slopes while clipping first \(y\),
then \(Y\), decreases the full lower function by a fixed multiple of
the distance clipped. Thus no \(O(\eps)\) displacement assumption has
been made. Clipping the smooth star sum alone would be invalid.

After clipping put \(y=\delta\eps u\), \(Y=\delta\eps v\), with
\(0\le u\le Q,\ 0\le v\le S\).
For \(y=Y=0\), the contact systems give
\[
 p_y^*=\frac{z(1+\beta\eps)}{L+(Q\beta-\alpha)\eps},\qquad
 -r_y^*=\frac{z(1+\beta\eps)}{L+(S\beta-\alpha)\eps},
\]
with \(p_x^*=Q(p_y^*-1)\) and \(r_x^*=S(r_y^*+1)\).
Applying \(n_1,-n_1\) and expanding gives the first coefficient
\(z(2\alpha-\beta)/L^2\) on the two axis rays.
The displayed transverse slope contributes
\(\delta(2\theta-1)(u+v)/L^2=(2\gamma-\delta)(u+v)/L^2\).
The endpoint gauges remain \(Q,S\) throughout the clipped box, so the
full first coefficient is
\[
 \frac{z(2\alpha-\beta)+(2\gamma-\delta)(u+v)}{L^2}.
\]
Its minimum over the box \(0\le u\le Q\), \(0\le v\le S\),
equivalently over \(0\le u+v\le z\), selects the same endpoint in both
caps and equals
\begin{equation}\label{eq:h1}
 h_1(z)=\frac z{L^2}[2\alpha-\beta+\min(0,2\gamma-\delta)].
\end{equation}
At \(2\gamma=\delta\), this first-order cost is flat, without implying
exact positive-parameter flatness.

\subsection{Matching centered uppers}\label{subsec:split-upper}

The functions \eqref{eq:h0h2} and \eqref{eq:h1} are Lipschitz near \(T\).
Their uniform expansions and \eqref{eq:complete-square} imply
\[
 c_{K_\eps}(P)\ge\Cstar+\eps h_j(T)-C\eps^2
\]
for every actual minimizer in orientation \(j\).
To match these bounds, set \(Q=S=B\) and choose the centered constructions
in Table~\ref{tab:branches}; either indicated branch is allowed at equality.
\begin{table}[htbp]
\centering
\small
\begin{tabular}{lll}
\hline
Orientation&One branch&Other branch\\ \hline
\(0\)&moving if \(\delta-B\gamma\ge0\)&fixed if \(\delta-B\gamma\le0\)\\
\(2\)&fixed if \(\delta-B(\delta-\gamma)\ge0\)&moving if \(\delta-B(\delta-\gamma)\le0\)\\
\(1\)&axis if \(2\gamma-\delta\ge0\)&\(w\)-ray if \(2\gamma-\delta\le0\)\\ \hline
\end{tabular}
\caption{Centered branch choices. Fixed/moving refers to the coalescing
contact pair. In orientation \(1\), use \(q=-Be_1\) or \(q=Bw_\eps\)
and \(s=-q\).}\label{tab:branches}
\end{table}

In orientations \(0,2\), use opposite selected intersections, so
\(r=-p\), \(s=-q\). Of the \(32\) side/generator incidences there are
four selected zero-limit contacts, two other coalescing zero-limit
incidences, and \(26\) positive-limit residuals. The two coalescing
first residuals are nonnegative by the branch conditions in the table.
These signs follow directly from the residual coefficients already
displayed: centering makes opposite choices agree, and the alternative
slack changes sign at precisely those thresholds. Selected contacts
are exact. All other slacks and four corner turns have positive
limits, and the selected star forms have strict generic limiting
gaps from their competitors.

At a threshold no favorable second-order sign is assumed. Let a
centered intersection or first-jet polygon have unit-normal
inequalities \(a_i(\eps)\cdot x\le b_i(\eps)\).
Its limiting inradius is positive, so \(b_i(\eps)\ge r_0>0\).
The residual estimates imply
\[
 a_i(\eps)\cdot g\le b_i(\eps)+M\eps^2
\]
for every body generator \(g\). Thus
\(g\in(1+(M/r_0)\eps^2)P\).
This centered dilation repairs all residuals simultaneously, preserves
genuine corners, and changes the bounded gauge sum only by \(O(\eps^2)\).

For orientation \(1\), choose the preferred radial endpoint and
opposite star intersections. There are four prescribed zero-limit
contacts and \(28\) positive-limit incidences; the unused coalescing
pair is strictly inside the limiting centered polygon. The selected
contacts persist. Before any harmless dilation, the radial endpoint
gauges are exactly \(B\), and the selected star forms give the actual
star gauges for the fixed generic direction.

We have therefore obtained actual centered enclosures with costs
\(\Cstar+\eps h_j(T)+O(\eps^2)\). Localization, the lower bounds, and
\(V\le W\) prove both expansions of Proposition~\ref{prop:splitting}.
Since \(T/(T-1)^2=B\), evaluating \(h_j(T)\) gives
\eqref{eq:splitting-coefficients}.

\begin{remark}[Selected-slice consistency]\label{rem:slice}
For \((\alpha,\beta,\gamma,\delta)=(-t,-1,1,2)\), the coefficients
become \(\kappa_0=\kappa_2=Bt-\tfrac12\) and
\(\kappa_1=B(1-2t)\), agreeing with \cite{LSlice}.
The general comparison does not assume the special ratio
\(\delta=2\gamma\) that flattens the plateau coefficient at first order.
\end{remark}

\section{Insertion into an edge}\label{sec:edge}

The other generic stratum is
\begin{equation}\label{eq:edge-family}
 \begin{gathered}
 K_\eps=\conv\{\pm e_1,\pm e_2,\pm v_\eps,\pm w_\eps\},\\
 v_\eps=(1+\alpha\eps,1+\beta\eps),\quad
 w_\eps=(1+a\eps,\sigma+b\eps),\quad
 0<\sigma<1,\quad\eta=a-\sigma\alpha>0 .
 \end{gathered}
\end{equation}
Its order is \(e_1,w_\eps,v_\eps,e_2,-e_1,-w_\eps,-v_\eps,-e_2\).
The new turn is \(\eta\eps+(a\beta-\alpha b)\eps^2\), while the other
three limiting turns are \(\sigma,1-\sigma,1\). It is therefore a
genuine octagon for all sufficiently small positive parameters.

\begin{proposition}[Generic edge coefficient]\label{prop:edge}
Under\/ \textup{(H1)--(H2)}, both indices of \eqref{eq:edge-family} have
expansions
\[
 V(K_\eps)=\Cstar+m\eps+O(\eps^2),\qquad
 W(K_\eps)=\Cstar+m\eps+O(\eps^2),
\]
where
\begin{equation}\label{eq:edge-coefficient}
 m=\min\left\{
 B(2\beta-\alpha)-\frac{T\eta}{\rho\max(\sigma,1-\sigma)},\
 B(2\alpha-\beta),\ -B(\alpha+\beta)\right\}.
\end{equation}
In particular,
\begin{equation}\label{eq:edge-negative}
 m\le-\frac{T\eta}{3\rho\max(\sigma,1-\sigma)}<0 .
\end{equation}
The constants may depend on the fixed direction and \(\sigma\).
\end{proposition}
\begin{proof}
The underlying moving hexagon \(H_\eps=\conv\{\pm e_1,\pm e_2,\pm v_\eps\}\)
has polar forms
\[
 n_0=\left(1,-\frac{\alpha\eps}{1+\beta\eps}\right),\quad
 n_1=\left(-\frac{\beta\eps}{1+\alpha\eps},1\right),\quad n_2=(-1,1).
\]
In the octagon the first form splits into
\begin{equation}\label{eq:edge-normals}
 n_l=\left(1,-\frac{a\eps}{\sigma+b\eps}\right),\qquad
 n_u=\frac{(w_y-v_y,\ v_x-w_x)}{\det(v_\eps,w_\eps)} .
\end{equation}
The gauge is the maximum of the absolute values of
\(n_l,n_u,n_1,n_2\). On the cusp rays these forms agree exactly with
the corresponding unsplit forms:
\[
 n_l\cdot e_1=n_0\cdot e_1=1,\qquad
 n_u\cdot v_\eps=n_0\cdot v_\eps=1.
\]
Thus zero transverse coordinate still gives the corresponding radial
point in the edge rows of Table~\ref{tab:active}. Expansion gives
\[
 n_l-n_0=\eta\eps(0,-1/\sigma)+O(\eps^2),\qquad
 n_u-n_0=\frac{\eta\eps}{1-\sigma}(-1,1)+O(\eps^2).
\]
The crucial difference has a fixed-sector sign:
\begin{equation}\label{eq:edge-normal-gap}
 (n_l-n_u)\cdot(x,y)
 =\frac{\eta\eps}{\sigma(1-\sigma)}(\sigma x-y)+O(\eps^2),
\end{equation}
uniformly on bounded sets. Fix sectors about the positive \(e_1\)-
and \(v_0=(1,1)\)-rays on which \(\sigma x-y\) is respectively
positive and negative, bounded away from zero. Then take \(\eps\)
small. This excludes the irrelevant split form on fixed cusp
neighborhoods despite the gap being only order \(\eps\). Opposite
rays follow by symmetry, justifying the edge rows of
Table~\ref{tab:active} and Lemma~\ref{lem:corner-reset}.

The underlying-hexagon contact lists and star forms are
\[
 \begin{array}{c|c|c}
 j&(h_A,h_B,h_C,h_D)&\text{star forms}\\ \hline
 0&(v_\eps,-e_1,-v_\eps,e_1)&n_l\text{ or }n_u,\text{ and opposites}\\
 1&(e_2,-v_\eps,-e_2,v_\eps)&n_1,-n_1\\
 2&(-e_1,-e_2,e_1,e_2)&n_2,-n_2 .
 \end{array}
\]
Every actual polygon contains these selected points. In orientation
\(0\), retaining both gauge choices independently at both star
corners gives four analytic summed branches with the same
zero-limit transverse cancellation.

Differentiating the unsplit contact systems gives the three first
coefficients
\[
 \frac{z(2\beta-\alpha)}{L^2},\qquad
 \frac{z(2\alpha-\beta)}{L^2},\qquad
 -\frac{z(\alpha+\beta)}{L^2}.
\]
Only orientation \(0\) acquires an additional term.
At \(p^*=(z/L,S/L)\) the two normal changes evaluate to
\(-\eta S/(\sigma L)\) and \(-\eta Q/((1-\sigma)L)\).
At \(-r^*=(z/L,Q/L)\), exchange \(Q,S\). The extra first coefficient is
\begin{equation}\label{eq:edge-max}
 \frac{\eta}{L}
 \left[\max\left(-\frac S\sigma,-\frac Q{1-\sigma}\right)
       +\max\left(-\frac Q\sigma,-\frac S{1-\sigma}\right)\right].
\end{equation}
It is convex and symmetric at fixed \(z\), and its centered minimum
is \(-\eta z/[L\max(\sigma,1-\sigma)]\).
The other two star orientations have strict limiting gaps from
the split forms. The ordinary reset, uniform finite-branch errors,
and \eqref{eq:complete-square} therefore give the actual unrestricted
lower bound with coefficient \eqref{eq:edge-coefficient}.

For matching centered uppers set \(Q=S=B\) and use the moving-hexagon
star intersections. They have four exact prescribed contacts and
strictly positive remaining old-generator residuals at zero.
The extra point \((1,\sigma)\) lies strictly inside each limiting
centered quadrilateral: each side residual is affine in \(\sigma\),
its two endpoint values are nonnegative, and they are not both zero,
since \(e_1,(1,1)\) do not lie on one polygon side at \(B\).
Hence the extra pair remains inside for small \(\eps\).
The actual maximum split gauge is used for the orientation-\(0\)
cost. These feasible centered enclosures match all three coefficients,
proving both expansions.

The three unsplit slopes at \(T\) sum to zero. Insertion subtracts
\(D=T\eta/[\rho\max(\sigma,1-\sigma)]>0\) from one of them.
Their minimum is at most their average \(-D/3\), which proves
\eqref{eq:edge-negative}.
\end{proof}

Thus generic edge-interior insertion lowers both indices at first
order. It is a distinct limiting stratum; neither generic calculation
alone proves the complete path theorem.

\section{Normalization and boundary directions}\label{sec:boundary}

\begin{lemma}[Two limiting strata]\label{lem:strata}
Every path of Theorem~\ref{thm:main}, after an invertible analytic
linear normalization, a symmetry of \(H\), and sign/label choices,
has one of the two displayed normal forms up to \(O(\eps^2)\)
vertex errors. Its first-order parameters satisfy either
\(\gamma\ge0,\ \delta\ge\gamma\), or
\(0<\sigma<1,\ \eta=a-\sigma\alpha\ge0\).
\end{lemma}
\begin{proof}
Every extreme vertex of \(H\) must occur among the finite limiting
generators. Three opposite pairs therefore account for its three
extreme pairs. The fourth pair cannot tend strictly inside \(H\):
the other three pairs have hull converging to \(H\), containing a
fixed neighborhood of that interior point, so the fourth moving
pair would fail to be extreme. Its limit either duplicates a vertex
pair or lies in the relative interior of an edge pair. An edge
endpoint is already the first case.

Choose two actual representatives tending to independent vertices.
The inverse of their column matrix fixes them exactly to \(e_1,e_2\),
after a fixed initial normalization. It is analytic at zero for
linear original paths, giving the remaining first jets with
\(O(\eps^2)\) errors. Symmetries of \(H\) send the chosen edge or
vertex to the displayed positions.

For vertex splitting choose the later coalescing member in
counterclockwise order to be the fixed representative \(-e_1\).
The resulting body order is the one in \eqref{eq:split-family};
the two short-turn first coefficients are \(\gamma\) and
\(\delta-\gamma\), proving the closed inequalities.
Choosing the earlier member can give the opposite cone, and must
not be combined with the positive-cone inequalities without
relabelling. An order switch near zero would require a same-ray
collision, incompatible with eight actual vertices.

Explicitly, the opposite-order normalization is
\begin{equation}\label{eq:alternative-normalization}
 A_\eps=
 \begin{pmatrix}
 (1-\gamma\eps)^{-1}&0\\
 \delta\eps(1-\gamma\eps)^{-1}&1
 \end{pmatrix}.
\end{equation}
It sends \(-w_\eps\) to \(e_1\) and fixes \(e_2\).
Relabel \(w'=-A_\eps e_1,\ v'=A_\eps v_\eps\); their first
coefficients are
\[
 (\alpha',\beta',\gamma',\delta')
   =(\alpha+\gamma,\beta+\delta,-\gamma,-\delta).
\]
Thus \(\gamma<0,\ \delta<\gamma\) becomes the positive generic
cone; the corresponding \(\gamma=0\) boundary is covered as well.
For edge insertion, the new turn
\(\eta\eps+O(\eps^2)\) forces \(\eta\ge0\).
\end{proof}

The linearized boundary model need not itself have eight vertices.
For instance, \(\delta=\gamma\) is exactly collinear in the
linear splitting model, but the normalized analytic path can open
at second order. Likewise \(\gamma=0\) or \(\eta=0\) can have
quadratic opening. The indices and Lemma~\ref{lem:metric} apply to
the full-dimensional convex hull even with redundant generators,
so these directions are retained.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
In the interiors of the closed cones of Lemma~\ref{lem:strata},
Propositions~\ref{prop:splitting} and \ref{prop:edge} give the
common derivative. The final coefficients extend continuously
to the closed cones: they use linear functions, positive parts,
finite minima/maxima, and the fixed positive denominator
\(\max(\sigma,1-\sigma)\). In particular no ratio
\(\gamma/\delta\) remains in the splitting coefficient.

For a boundary splitting direction replace
\((\gamma,\delta)\) by \((\gamma+h,\delta+2h)\);
for a boundary edge direction replace \(a\) by \(a+h\), with
fixed \(h>0\). These are generic, and their hulls differ from the
boundary linear model by at most \(C_0\eps h\) in Hausdorff distance.
All lie in one neighborhood of \(H\), so Lemma~\ref{lem:metric}
gives, for \(I=V,W\),
\[
 |I(K_\eps(p_h))-I(K_\eps(p))|\le C\eps h
\]
with \(C\) independent of small \(\eps,h\). Write \(k(p)\) for
the continuous coefficient. For fixed \(h\), first let
\(\eps\downarrow0\) in the generic expansion. Then
\[
 \limsup_{\eps\downarrow0}
 \left|\frac{I(K_\eps(p))-\Cstar}{\eps}-k(p)\right|
 \le Ch+|k(p_h)-k(p)|.
\]
Letting \(h\downarrow0\) proves the same individual finite right
derivative for both indices on every boundary direction.

Finally, the exact normalized path differs from its linear
first-jet model by \(O(\eps^2)\) in vertex coordinates and in
Hausdorff distance. Linear invariance and Lemma~\ref{lem:metric}
make its index error \(O(\eps^2)\), preserving the derivative.
The fixed-generic-direction quadratic estimates persist too.
At the boundary this argument gives only common derivatives and
an \(o(\eps)\) gap: the generic quadratic constants need not stay
bounded as \(h\downarrow0\). This is the scope claimed in the theorem.
\end{proof}

%% file: main.bbl
\begin{thebibliography}{9}
\small\setlength{\itemsep}{3pt}\setlength{\parskip}{0pt}
\bibitem{BL}
K.~Bezdek and A.~E. Litvak, On the vertex index of convex bodies,
\emph{Advances in Mathematics} \textbf{215} (2007), no.~2, 626--641.
\href{https://doi.org/10.1016/j.aim.2007.04.016}{doi:10.1016/j.aim.2007.04.016}.
Public text: \href{https://arxiv.org/abs/1110.4334v1}{arXiv:1110.4334v1}.
\bibitem{Hexagon}
R.~Barritz, \emph{The vertex index of the affine-regular hexagon},
Version~1, 28 October 2026.
\href{https://doi.org/10.5281/zenodo.23733326}{doi:10.5281/zenodo.23733326}.
\bibitem{FirstOrder}
R.~Barritz, \emph{Symmetric octagons with vertex index above the hexagonal value},
Version~1, 31 October 2026.
\href{https://doi.org/10.5281/zenodo.23847073}{doi:10.5281/zenodo.23847073}.
\bibitem{QuadraticGap}
R.~Barritz, \emph{A quadratic symmetry-breaking gap for symmetric octagons},
Version~1, 1 November 2026.
\href{https://doi.org/10.5281/zenodo.23863711}{doi:10.5281/zenodo.23863711}.
\bibitem{LSlice}
R.~Barritz, \emph{Equality and symmetry breaking in a planar octagon family},
Version~1, 2 November 2026.
\href{https://doi.org/10.5281/zenodo.23886038}{doi:10.5281/zenodo.23886038}.
\bibitem{AIMR}
R.~Barritz, \emph{AI Assisted Mathematical Research Public Release Standard},
version~2.6, editorial edition~2, 31 October 2026.
\href{https://doi.org/10.5281/zenodo.23844700}{doi:10.5281/zenodo.23844700}.
\bibitem{Readability}
R.~Barritz, \emph{Organization and readability of mathematical papers prepared with AI},
Version~1, 31 October 2026.
\href{https://doi.org/10.5281/zenodo.23844043}{doi:10.5281/zenodo.23844043}.
\end{thebibliography}
